\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{navy}{HTML}{163D60}
\usepackage[colorlinks=true,allcolors=navy]{hyperref}
\hypersetup{pdftitle={Sharp Coefficients for Shellsort with Exceptional Gaps},
  pdfauthor={Christopher D. Long},
  pdfkeywords={Shellsort, restricted gaps, average complexity, stochastic order}}
\newcommand{\A}{\mathcal A}
\newcommand{\E}{\mathbb E}
\newcommand{\lcm}{\operatorname{lcm}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{\vspace{-1.2cm}Sharp Coefficients for Shellsort\\with Exceptional Gaps}
\author{Christopher D. Long}
\date{December 8, 2026}
\begin{document}
\maketitle
\begin{abstract}
For Shellsort with an eventually periodic set of permitted gaps, suppose the
period and the allowed residues have greatest common divisor $d>1$.
Only finitely many permitted gaps fail to be multiples of $d$. Yu gave an
attainable leading coefficient for each choice of these exceptional gaps.
We prove a matching lower bound for every table making that choice, even when
the exceptions occur among the other passes and the preceding chains are far
from sorted. The proof uses stochastic ordering of the output at successive
positions of a chain. A separate comparison count shows that the remainder
after the leading term of order $n^{3/2}$ has order $n\log n$.
\end{abstract}

\section{The coefficient problem}

We study Shellsort~\cite{shell} in the model of Yu~\cite{yu}. A table consists of decreasing positive
gaps below $n$, with no repeats and final gap $1$. Each pass $S_h$ sorts the positions in each
residue class modulo $h$ by straight insertion. The input is a uniform random
permutation of $n$ distinct keys. A table can depend on $n$ and is fixed before
the input is drawn. We count all key comparisons, including failed tests that
stop an insertion.

Fix a set $\A\subseteq\{2,3,\ldots\}$ of permitted nonfinal gaps. Above a
fixed cutoff, membership is determined by a nonempty set $R$ of residues
modulo $q$. Throughout, assume
\[
 d=\gcd\bigl(\{q\}\cup R\bigr)>1,
 \qquad B=\{h\in\A:d\nmid h\}.
\]
The set $B$ of exceptions is finite. Write $m_n(\A)$ for the minimum expected
cost among legal tables. Yu~\cite[Theorem~1.1 and Corollary~5.2]{yu}
determined its order and the leading coefficient in several cases, including
$d=2$ and nested divisor exceptions. For arbitrary exceptions, Yu constructed
tables with a specified leading coefficient and asked whether minimizing it
gives the true optimum~\cite[(5.1) and Section~6]{yu}. We answer this question
affirmatively.

Form $H=(h_1,\ldots,h_t)$ by listing any subset of $B$ in decreasing order
and appending $1$. The empty subset gives $H=(1)$. For a table, its
\emph{exception list} is the result of deleting all multiples of $d$. Thus
$H$ records the exceptions and the compulsory final pass, even if they do
not form a suffix. Put $D_0=d$ and $D_j=\gcd(D_{j-1},h_j)$. Yu's coefficient is
\begin{equation}\label{eq:coefficient}
 c(H)=\frac{\sqrt{\pi}}8\sum_{j=1}^t
 \frac{D_{j-1}-D_j}{h_j\sqrt{D_{j-1}}},\qquad
 c_*=\min_H c(H).
\end{equation}

\begin{theorem}\label{thm:main}
Let $m_n(\A,H)$ be the minimum expected cost among tables with exception
list $H$. For all sufficiently large $n$, uniformly over these lists,
\begin{equation}\label{eq:bounds}
 \log_2(n!)-O_{\A}(n)
 \ \le\ m_n(\A,H)-c(H)n^{3/2}
 \ \le\ O_{\A}(n\log n).
\end{equation}
Consequently $m_n(\A)=c_* n^{3/2}+\Theta_{\A}(n\log n)$, and for all
sufficiently large $n$ every exact minimizer has $c(H)=c_*$.
\end{theorem}

The upper bound is Yu's construction~\cite[Section~5, pp.~11--12]{yu}.
It places a prefix of multiples of $d$ before the chosen suffix $H$.
The difficulty in the converse is that a general table may leave substantial
disorder inside a residue class before a pass that decreases $D_j$.
Yu's transfer estimate~\cite[Lemma~5.1]{yu} controls the error in terms of
the largest local displacement. We obtain a one-sided estimate in expectation
that is uniform in this displacement. We also retain enough of the cost inside
classes to bound the remainder in~\eqref{eq:bounds}.

\section{Comparing residue classes}

Number positions from zero. Use independent uniform keys in $(0,1)$, writing
$X$ for this input array. Replacing the keys by their ranks preserves the
comparisons and gives a uniform permutation. Independence between classes
below refers to the original continuous-key model.

\begin{lemma}\label{lem:order}
Apply any fixed sequence of gap passes to $m$ independent, identically
distributed continuous keys. If the output is $Z$, then
$\Pr(Z_j>u)\le\Pr(Z_{j+1}>u)$ for every $u$ and $0\le j<m-1$.
\end{lemma}
\begin{proof}
We adapt the padding argument in Poonen's proof of order preservation
\cite[Propositions~1--2]{poonen} to two overlapping random inputs.
Take independent keys $U_0,\ldots,U_m$ with the given law and run the same
passes on the two arrays
\[
 (U_0,\ldots,U_{m-1},+\infty),\qquad
 (-\infty,U_1,\ldots,U_m).
\]
The first dominates the second coordinatewise. Each pass preserves this
inequality because every order statistic is nondecreasing in every input.
The sentinels remain at the two ends. Deleting the sentinel in either array
therefore gives the corresponding length-$m$ run, with residue classes
relabelled by a shift in the second array. At common position $j+1$ the first
output has the law of $Z_{j+1}$ and the second has the law of $Z_j$.
\end{proof}

Write $I_h(z)$ for the number of pairs $i<j$ with $z_i>z_j$ and
$h\mid j-i$. The $h$-pass costs between $I_h(z)$ and $I_h(z)+n$
comparisons. Indeed each successful shift accounts for one inversion
within a chain, and each insertion makes at most one further test.

\begin{proposition}\label{prop:transfer}
Let $Z=PX$ for a fixed, possibly empty prefix $P$ whose gaps are all
multiples of $D$. For $h\ge1$ put $e=\gcd(D,h)$, $b=h/e$ and
$L=Db=\lcm(D,h)$. Then
\begin{equation}\label{eq:transfer}
 \E I_h(Z)\ \ge\ \E I_L(Z)+\frac1b\E I_e(S_D X)-n(D/e-1).
\end{equation}
\end{proposition}
\begin{proof}
The prefix preserves each class modulo $D$. On each class it acts by the
sequence of gaps divided by $D$, with oversized gaps acting trivially. The
outputs in distinct classes are independent. Within a class the marginals
are stochastically ordered by Lemma~\ref{lem:order}.

Let $T(z)=I_e(z)-I_D(z)$ count the $e$-inversions between distinct
$D$-classes. Fix a position $i$ and another $D$-class $s$ with
$s\equiv i\pmod e$. List the positions in $s$ after $i$ as
$j_1<\cdots<j_a$. The probabilities $p_k=\Pr(Z_i>Z_{j_k})$ are
nonincreasing in $k$ by independence and stochastic order. If $a>0$, the
condition $h\mid j_k-i$ selects one residue class of $k$ modulo $b$,
since $j_k=j_1+(k-1)D$ and $\gcd(D/e,b)=1$.

For any residue $r$ modulo $b$,
\[
 \left|\sum_{\substack{1\le k\le a\\ k\equiv r\pmod b}}p_k
       -\frac1b\sum_{k=1}^a p_k\right|\le1.
\]
Indeed, on any initial segment of length $v$, the count of selected indices
differs from $v/b$ by at most one. Integrate over the initial segments
$\{k:p_k>u\}$ for $0\le u\le1$. The empty list contributes zero.
There are $D/e-1$ other compatible classes for each $i$. Summing and
observing that the within-class $h$-inversions are exactly the $L$-inversions
gives
\[
 \left|\E I_h(Z)-\E I_L(Z)-\frac1b\E T(Z)\right|\le n(D/e-1).
\]

Finally, sorting each $D$-class can only decrease $T$. When inverted keys
$x>y$ in one class are exchanged, an intervening key in another compatible
class removes two cross inversions if its value is between $y$ and $x$.
Otherwise its contribution is unchanged. Keys outside the interval have
unchanged total contribution. Since $S_D Z=S_D X$ and a $D$-sorted array
has no $D$-inversions, $T(Z)\ge T(S_D Z)=I_e(S_D X)$. This proves
\eqref{eq:transfer}.
\end{proof}

\section{Accounting for all passes}

For fixed $a\ge2$ and an input $X_m$ of length $m$, the two-pass formula
of Janson and Knuth~\cite[Theorem~2, (9.2)]{jk}, specialized to
$(c,h,g)=(1,a,1)$, gives
\[
 \E I_1(S_a X_m)=\frac{\sqrt\pi(a-1)}{8\sqrt a}\,m^{3/2}+O_a(m).
\]
See also Yu~\cite[(5.2)]{yu} and the earlier analysis of Yao~\cite{yao}.
For $a=1$ the count vanishes. In each of the $e$ residue classes,
$S_D$ acts with gap $a=D/e$ and the relative ranks are uniform. Their
lengths are $n/e+O(1)$. Thus for fixed $D,h$ as in Proposition~\ref{prop:transfer},
\begin{equation}\label{eq:pass}
 \frac1b\E I_e(S_D X)
 =\frac eh\cdot e\cdot\frac{\sqrt\pi(D/e-1)}{8\sqrt{D/e}}
    \left(\frac ne\right)^{3/2}+O_D(n)
 =\frac{\sqrt\pi(D-e)}{8h\sqrt D}\,n^{3/2}+O_D(n).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take any table with exception list $H$. Before $h_j$, all earlier gaps
are multiples of $D_{j-1}$, since this divisor divides $d$ and every
earlier entry of $H$. At each strict decrease $D_{j-1}>D_j$, apply
\eqref{eq:transfer} and~\eqref{eq:pass} with $D=D_{j-1}$ and $h=h_j$.
The terms involving $I_e(S_D X)$, less the discrepancy errors, sum to
at least $c(H)n^{3/2}-O_{\A}(n)$. The number of terms is bounded by
$|B|+1$ and each $D$ divides $d$, so the error is uniform.

At the first strict decrease, retain the additional term $\E I_L(Z)$
in~\eqref{eq:transfer}. Such a decrease exists because $D_0=d>1$
and $D_t=1$. Let $C_P$ be the number of comparisons in the entire prefix
before this pass. No part of $C_P$ has entered the preceding sum.
An auxiliary comparison sort runs $P$, insertion-sorts the $L$ classes,
then merges them by repeatedly finding the least remaining head. The final
two steps cost at most $I_L(Z)+n+(L-1)n$ comparisons. Here $L$ is bounded
in terms of $\A$ because the first decreasing step uses a gap in
$B\cup\{1\}$. Distinct input rankings need distinct leaves in the auxiliary
sort's binary comparison tree, since the outcome path determines the
permutation of the keys. For leaf depths $a_1,\ldots,a_{n!}$ the sum
$\sum_i 2^{-a_i}$ is at most one, by splitting unit mass equally at each
branch. Convexity gives mean depth at least $\log_2(n!)$. Hence
\[
 \E C_P+\E I_L(Z)\ge\log_2(n!)-O_{\A}(n).
\]
Adding proves the lower bound for every table with this list. The upper
bound follows from Yu's fixed-suffix construction~\cite[(5.1)]{yu}.
There are finitely many lists, so a coefficient strictly larger than $c_*$
eventually loses to a minimizing one. Finally $\log_2(n!)=\Theta(n\log n)$.
\end{proof}

\section{An example with two exceptions}

Allow all positive multiples of $6$ together with $14$ and $13$ as nonfinal
gaps. The larger exception lowers the divisor from $6$ to $2$. Using the
smaller one first lowers it directly to $1$. In units of~$\sqrt\pi/(8\sqrt6)$,
formula~\eqref{eq:coefficient} gives the following costs.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Exception list $H$ & Divisors after the passes & $8\sqrt6\,c(H)/\sqrt\pi$ \\
\midrule
$(1)$       & $1$     & $5$ \\
$(14,1)$    & $2,1$   & $2/7+\sqrt3$ \\
$(13,1)$    & $1,1$   & $5/13$ \\
$(14,13,1)$ & $2,1,1$ & $2/7+\sqrt3/13$ \\
\bottomrule
\end{tabular}
\end{center}
Since $\sqrt3>9/7$, the unique minimizing list is $(13,1)$. Every exact
minimizer eventually omits $14$ and uses $13$. The theorem leaves open
the coefficient of the $n\log n$ remainder, including whether that
coefficient has a limit.

\section*{Acknowledgment of AI assistance}
OpenAI models were used extensively to develop the argument, draft the text,
check the proof and verify references.


\begin{thebibliography}{9}
\raggedright

\bibitem{jk}
Svante Janson and Donald E. Knuth.
\href{https://doi.org/10.1002/(SICI)1098-2418(199701/03)10:1/2\%3C125::AID-RSA6\%3E3.0.CO\%3B2-X}{Shellsort with three increments}.
\emph{Random Structures \& Algorithms} \textbf{10} (1997), nos.~1--2,
125--142. Numbering follows
\href{https://arxiv.org/abs/cs/9608105v1}{arXiv:cs/9608105v1}.

\bibitem{poonen}
Bjorn Poonen.
\href{https://math.mit.edu/~poonen/papers/shell.pdf}{The worst case in Shellsort and related algorithms}.
\emph{Journal of Algorithms} \textbf{15} (1993), no.~1, 101--124.

\bibitem{shell}
D. L. Shell.
\href{https://doi.org/10.1145/368370.368387}{A high-speed sorting procedure}.
\emph{Communications of the ACM} \textbf{2} (1959), no.~7, 30--32.

\bibitem{yao}
Andrew Chi-Chih Yao.
\href{https://doi.org/10.1016/0196-6774(80)90003-6}{An analysis of $(h,k,1)$-Shellsort}.
\emph{Journal of Algorithms} \textbf{1} (1980), no.~1, 14--50.

\bibitem{yu}
Miaozhen Yu.
\emph{Spectral Contraction for Shellsort with Restricted Gaps}.
Preprint, \href{https://arxiv.org/abs/2612.04444v1}{arXiv:2612.04444v1}
[cs.DS], submitted December 2, 2026.
\end{thebibliography}
\end{document}